\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,array,longtable,booktabs,calc}
\usepackage[colorlinks=true,allcolors=blue,bookmarksnumbered=true,bookmarksopen=true]{hyperref}
\usepackage{bookmark}
\usepackage{tikz}\usetikzlibrary{arrows.meta,positioning}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}}
\title[Exact dynamic range LIS]{Exact dynamic range LIS with a shared search tree}
\author{ENTROPYOUTOFENTROPY}
\email{maradona20200204@gmail.com}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
We present a randomized word-RAM structure for exact dynamic range longest increasing subsequence lengths. Under the stated precursor interfaces, initialization and space are $O(n^{1+1/\log_2\log_2 n})$, while assignments take $O(n^{2/3}\log^{16}n)$ amortized time and queries take the same bound in worst-case time. The construction shares normalized pivot profiles in a search tree, builds snapshot groups without expanding their memberships, and maintains immutable groups through sparse overrides. For a polynomial operation horizon and the stated answer-only adaptive adversary, all answers are simultaneously exact with probability at least $1-\delta$. The cost bounds hold for every sample.
\end{abstract}
\maketitle

\section*{Notation}
\pdfbookmark[1]{Notation}{notation}
The tables collect the mathematical symbols and named operations used in the paper. Local meanings are listed separately when a letter is reused. Section numbers refer to the numbered sections of the main text.

\begingroup\small
\renewcommand{\arraystretch}{1.15}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.30\textwidth}>{\raggedright\arraybackslash}p{.51\textwidth}>{\raggedright\arraybackslash}p{.12\textwidth}@{}}
\toprule Symbol & Meaning & Location\\\midrule
\endfirsthead
\multicolumn{3}{l}{\textit{Notation (continued)}}\\
\toprule Symbol & Meaning & Location\\\midrule
\endhead
\bottomrule\endfoot
\multicolumn{3}{l}{\textbf{Problem, parameters and complexity}}\\
$A,\ A[i],\ A[l..r]$ & Current array, its entry at position $i$, and its positional subarray from $l$ through $r$; empty entries are skipped. & 1--2\\
$n$ & Number of fixed array positions. & 1\\
$\operatorname{LIS}$ & Length of a longest strictly increasing subsequence. & 1\\
$l,r$ & Left and right endpoints of a range query. & 1--2\\
$T,\delta$ & Polynomial operation horizon and allowed probability of any incorrect answer over that horizon. & 1\\
$h$ & Logarithmic scale, $3+\lfloor\log_2(n+1)\rfloor$. & 1\\
$b,\tau$ & Block length and cap for the independent capped index; both are $\lceil n^{2/3}\rceil$ in the construction. & 2\\
$m$ (block count) & $\lceil n/b\rceil$; distinct from the static schedule parameter below. & 8.1\\
$s$ & Upper bound $\lceil n/w\rceil$ on the number of sampled pivots. & 2\\
$B$ & Sampling accuracy parameter $\lceil\log_2(2T/\delta)\rceil$. & 2\\
$w$ & Largest power of two at most $\tau/(2B)$; sampling-stratum length. & 2\\
$R$ & Assignments per epoch, $\lceil n^{1/3}\rceil 2^{\lfloor H/(L+1)\rfloor}$; the fallback uses $\lfloor\tau/2\rfloor$. & 8.2, 9.1\\
$u,q$ (run counts) & Numbers of assignments and queries in the total-cost bound. & 8.2\\
$\alpha,\beta$ (exponents) & Parameters in $\tau=n^\alpha$, $b=n^\beta$, used only in the bottleneck analysis. & 1\\
$E(\alpha,\beta)$ & Maximum of the four operation-cost exponents in (7). & 1\\
$O,\Theta,o,\widetilde O$ & Asymptotic upper bound, tight order, strictly smaller asymptotic order, and upper bound suppressing powers of $\log n$. & Throughout\\
$\log_2,\ln,\log$ & Base-two logarithm, natural logarithm, and logarithmic factors whose constant base does not affect the stated asymptotic bounds. Exponent formulas explicitly use base two. & 1, 5.1\\
$\delta',\Lambda$ & Comparison parameters $\min\{\delta,1/(nT)\}$ and $1+\ln(nT/\delta')$. & 1\\
$a$ (comparison) & Tradeoff parameter of the cited Andersson theorem, set to $3/4$. & 1\\
$t,m$ (comparison counts) & Number of operations, $t\le T$, and expected assignments in the ideal run of the comparison bound. & 1\\
\multicolumn{3}{l}{\textbf{Keys, pivots and profiles}}\\
$A_{\min}$ & Minimum of the fixed key universe, used in tie-breaking ranks. & 2\\
$U$ & Upper endpoint of the ranked-key universe; $0$ and $U+1$ are sentinels. & 2\\
$z,y$ (keys) & A ranked key; $y$ specifically denotes the edited key in a single-key phase. & 2, 7\\
$p,q$ (positions) & Pivot positions; $q$ also denotes a positional cut in the static split routine. & 2, 4--5\\
$a_p$ & Pivot $p$'s snapshot floor, retained throughout the epoch. & 2\\
$a,c$ (floors) & Generic lower floor and the two pivot floors in the comparison proof; often $a=a_p$. & 3--5, 7\\
$L_p(l),R_p(r)$ & Best left and right continuation lengths for pivot $p$, evaluated in the reverse and forward orientations. & 2\\
$e$ (boundary) & Position immediately before the block whose incoming profile is considered. & 3\\
$D$ & Word being searched, possibly a full block, prefix or filtered word. & 3, 6--7\\
$M_D(u,v)$ & LIS length in $D$ restricted to keys in $(u,v]$. & 3\\
$g_{p,e}(v),g_p(v)$ & Incoming profile $M_{A[p+1..e]}(a_p,v)$; the boundary index is suppressed when fixed. & 3\\
$g^0_{p,e},g^0_p$ & Corresponding frozen snapshot profiles; superscript $0$ denotes snapshot state. & 3, 5--6\\
$g_{\mathrm{old}}$ & Input profile before committing the single-key phase. & 7.2\\
$u,v,t$ (key arguments) & Split key or lower threshold, upper cap, and intermediate split variable. & 3--7\\
$u',v'$ & Additional endpoints in the window inequality (2). & 3\\
$I$ & Permitted split interval in $\mathcal T_D$; in propagation, the interval where the two input profiles differ. & 3, 7.2\\
$\mathcal T_D(g,v;I)$ & Restricted max-plus transfer defined in (1). & 3\\
$[A,B]$ (local interval) & Clipped split interval in candidate sufficiency; these local endpoints are distinct from the array and sampling parameter. & 3.2\\
$-\infty$ & Value assigned to the maximum over an empty feasible set. & 3\\
\multicolumn{3}{l}{\textbf{Signatures, counting and static construction}}\\
$u_1,\ldots,u_d;\ d$ & Ordered candidates of one trie node and their number. & 3\\
$i,j$ & Local indices; also positional endpoints in the static recursion. Their ranges are specified where used. & 3--5\\
$f_i$ & Raw profile value $g_p(u_i)$ at the $i$th candidate. & Lemma 1\\
$C_i$ & Normalized score $i+\max_{j\ge i}(f_j-j)$ in (4). & Lemma 1\\
$\sigma$ & Binary signature $(C_{i+1}-C_i)_{i=1}^{d-1}$. & Lemma 1\\
$C^L,C^R$ & Child-local normalized scores in the merge proof; superscripts indicate left and right children. & Lemma 2\\
$m$ (merge size) & Number of candidates in the left child, used only in the merge proof. & Lemma 2\\
$j$ (merge cut) & Last left-child index whose old normalized value is at least the comparison line; $0$ if none. & Lemma 2\\
$F(t),J(t,v)$ (counting) & First pivot's profile through position $q$, and $M_{A[q+1..e]}(t,v)$, respectively. & 4, (5)\\
$H,L,m$ (schedule) & $H=h-2$, $L=1+\lfloor\log_2(H+1)\rfloor$, and local static group parameter $m=L+1$. & 5.1\\
$u,e$ (schedule) & Parameters of the external static-index schedule, both fixed to $1$; unrelated to split keys or block boundaries. & 5.1\\
$x,y$ (logarithms) & $\log_2 n$ and $\log_2 x$ in the preprocessing estimate. & 5.1\\
$X$ & Prepared dyadic positional cut in the static index. & Lemma 4\\
$z,t$ (returned splits) & Selected split at a dyadic cut and split recovered at the requested positional cut. & Lemma 4\\
$N$ & Candidate-trie node. & 5--6\\
$\operatorname{Base}(N,p)$ & Frozen lookup of pivot $p$'s signature at snapshot node $N$. & 5.2\\
\multicolumn{3}{l}{\textbf{Maintenance, search and correctness}}\\
$\eta$ & Signed constant added to a profile on one interval. & 6\\
$\alpha,\beta$ (endpoints) & Endpoints of the half-open correction interval $[\alpha,\beta)$; distinct from the exponents used in (7). & 6--7\\
$P,S;\ PyS,\ PS$ & Prefix and suffix of the edited block; versions with and without key $y$. Concatenation preserves positional order. & 7.1\\
$P_{<y},S_{>y}$ & Filtered words retaining keys below or above $y$. & 7.1\\
$F(t),J$ (edited block) & Incoming row extended through $P$, and the suffix score function $J=M_S$. & 7.1\\
$E(v)$ & Best score of a chain using edited key $y$, namely $F(y-1)+1+J(y,v)$. & 7.1\\
$B_-(v),B_+(v)$ & Absent-word optima with split respectively below $y$ or at least $y$. & 7.1\\
$V(v)$ & Present-version output profile of an unchanged downstream block. & 7.2\\
$k_j$ & Number of never-assigned positions of the canonical optimum in sampling stratum $j$. & 8.3\\
$\operatorname{Full}$ & Full-node search returning the best score for the given pivot, cap, word and lookup mode. & 6.2\\
$\mathrm{mode}$ & Frozen or current lookup mode. & 6.2\\
$k,c$ (pseudocode) & Signature identifier and decision cap selected from a group's table. & 6.2\\
$\operatorname{score}(\mathrm{mode},p,\cdot)$ & Snapshot or current pivot score at the leaf's key, according to the mode. & 6.2\\
$N.\mathrm{key},N.\mathrm{left},N.\mathrm{right}$ & Leaf key and child pointers in the search pseudocode. & 6.2\\
$N.\mathrm{overrides}$ & Map from overridden pivot IDs to current signature IDs. & 6.2\\
$D.\mathrm{explicit\_cut},D.\mathrm{frozen\_cut}$ & Decision-cap tables indexed by node and signature for the selected word. & 6.2\\
$\mathrm{ID}$ & Exact identifier for a pivot or interned signature, as specified by context. & 3, 5--6\\
$\lfloor\cdot\rfloor,\lceil\cdot\rceil$ & Floor and ceiling. & Throughout\\
$[a,b],(a,b],[a,b)$ & Closed, left-open and right-open intervals; key splits are integers. & Throughout\\
$\max,\min,\sum,\prod,\exp$ & Maximum, minimum, summation, product and exponential function. & Throughout\\
$\in,\le,\ge,<,>,=,\ne$ & Membership, order and equality relations. & Throughout\\
$\exists,\Longleftrightarrow,\square$ & Existential quantifier, logical equivalence and end-of-proof marker. & 4, proofs\\
$\{0,1\},\varnothing$ & Binary alphabet and empty set (including empty candidate lists). & 3--7\\
\end{longtable}
\endgroup

\subsection{1. Statement, dependencies and
scope}\label{statement-dependencies-and-scope}

An array has \(n\) fixed positions. Each contains a word-sized integer
or is empty. An assignment sets any one position to a value or clears
it. A query \([l,r]\) returns the \textbf{length} of a longest strictly
increasing subsequence of the occupied entries of that subarray.

\textbf{Theorem 1 (main result).}\label{thm:main} For a polynomial operation horizon \(T\ge 1\) and
\(0<\delta<1\) with \(\log(1/\delta)=O(\log(n+2))\), a randomized
word-RAM structure has the following bounds. The operation sequence may
depend on past answers. The initial array and the adversary's private
randomness are independent of the structure's random bits. The adversary
does not see the random bits, data structure, addresses or execution
times. With probability at least \(1-\delta\), every answer in the run
is exact. The cost bounds hold for every sample.

\subsubsection{Complexity comparison}\label{complexity-comparison}

The proposed construction lowers the balanced operation exponent from
\(3/4\) to \(2/3\), a difference of \(1/12\). The comparison uses
\href{https://hexagonmath.org/pdf/2612.07732v1\#page=2}{Andersson,
Theorem 1.2 {[}1{]}} at \(a=3/4\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2727}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3636}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Complexity
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Andersson
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Proposed result
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Initialization & \(\widetilde O(n^{5/4})\) &
\(O(n^{1+1/\log_2\log_2 n})\) \\
Space & \(\widetilde O(n^{5/4})\) & \(O(n^{1+1/\log_2\log_2 n})\) \\
Update & \(\widetilde O(n^{3/4})\) &
\textbf{\(\widetilde O(n^{2/3})\)} \\
Query & \(\widetilde O(n^{3/4})\) &
\textbf{\(\widetilde O(n^{2/3})\)} \\
\end{longtable}

\subsubsection{Explicit logarithmic
factors}\label{explicit-logarithmic-factors}

Here \(\widetilde O\) suppresses powers of \(\log n\). Updates are
\textbf{expected amortized} for Andersson and \textbf{amortized for
every sample} in the proposed construction. Both query bounds are
worst-case.

All logarithms in the exponent are base two. The initialization and
space bounds include the logarithmic factors, as shown in §5.1.

\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
Complexity & Andersson & Proposed result \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Initialization & \(O(n^{5/4}\log^5 n)\) &
\(O(n^{1+1/\log_2\log_2 n})\) \\
Space in words & \(O(n^{5/4}\log^6 n)\) &
\(O(n^{1+1/\log_2\log_2 n})\) \\
Update & \(O(n^{3/4}\log^6 n)\) & \(O(n^{2/3}\log^{16}n)\) \\
Query & \(O(n^{3/4}\log^3 n)\) & \(O(n^{2/3}\log^{16}n)\) \\
\end{longtable}

For Andersson, take \(\delta'=\min\{\delta,1/(nT)\}\) so that
\(\Lambda=1+\ln(nT/\delta')=O(\log n)\). This adds one logarithmic
factor to each of the four bounds in Theorem 1.2. More precisely, for an
adaptive run of \(t\le T\) operations with \(m\) expected assignments in
the ideal run, the expected total assignment cost is
\(O((m+t\delta')n^{3/4}\log^6 n)\), where \(t\delta'\le 1/n\).

The overhead above linear is easy to read directly from the exponent.
For \(n>2\),

\[
n^{1+1/\log_2\log_2 n}
= n\cdot 2^{(\log_2 n)/(\log_2\log_2 n)}
= n^{1+o(1)}.
\]

The multiplier grows faster than every fixed power of \(\log n\). The
proposed preprocessing bound is therefore almost linear, with no claim
of \(O(n\operatorname{polylog} n)\) preprocessing. The update and query
log powers are conservative. In the proof,
\(h=3+\lfloor\log_2(n+1)\rfloor\).

The construction uses two preprints.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \href{https://hexagonmath.org/pdf/2612.07732v1\#page=1}{Andersson,
  \emph{Exact Range-LIS under Updates}, Theorem 1.1 and Lemmas 2.2, 2.4
  {[}1{]}} for the capped structure, the window inequality and the
  static subarray index. Sections 4.1--4.2 of that paper give the pivot
  reduction and single-profile propagation on which this construction
  builds.
\item
  \href{https://hexagonmath.org/pdf/2612.06589v1\#page=12}{Akiba,
  \emph{Exact two-dimensional range LIS lengths in almost-linear time},
  Sections 3--6, Equation (8) {[}2{]}} for the static rectangle index
  with the schedule specified in §5.1, including the internal
  winning-site solvers of Lemmas 3.1 and 5.1. Section 5.1 below derives
  the required arbitrary positional split from their actual interface. A
  length-only API would not by itself justify that step. Section 9 gives
  an independent, more expensive initialization that avoids this
  dependency.
\end{enumerate}

\textbf{Main repair.} Initial groups are immutable. An edited profile
can leave its initial group without deleting its old record. Even when
every original member has moved, a frozen representative can still
compute a valid threshold using frozen \textbf{scores} and the
\textbf{current block word}. A query then follows its own current child
groups. This separates the proof into a size bound (§4), a construction
algorithm (§5), a maintenance algorithm (§6) and a complete update
schedule (§7).

\subsubsection{Contributions and relation to prior
work}\label{contributions-and-relation-to-prior-work}

The main contribution is a shared representation of pivot profiles
inside each block. The pivot reduction and capped index are supplied by
\href{https://hexagonmath.org/pdf/2612.07732v1}{Andersson {[}1{]}}, and
the almost-linear snapshot construction uses the rectangle-index
interface of \href{https://hexagonmath.org/pdf/2612.06589v1}{Akiba
{[}2{]}}. The additional ingredients developed here connect compression,
construction and maintenance.

\textbf{Exact shared search.} Section 3 normalizes a row on a node's
candidate set into a signature that preserves the rightmost maximizing
split. Child signatures are merged together with true terminal scores.
Keeping these scores is essential because equal child signatures alone
need not determine the parent. Independent child records also permit
partial queries to descend correctly.

\textbf{Constructible compression.} The counting argument in Section 4
bounds the number of distinct signatures. Section 5 turns that bound
into a construction that discovers runs and creates group records
without expanding all pivot--node incidences. Its arbitrary-position
split routine is derived from the winning-site interface of
\href{https://hexagonmath.org/pdf/2612.06589v1\#page=12}{Akiba {[}2{]}}.
This is the step supporting the claimed almost-linear initialization and
space.

\textbf{Stable snapshot groups with sparse live changes.} Section 6
retains immutable snapshot groups and stores current signatures of
individually changed rows in sparse overrides. A frozen representative
remains usable even after all its original members leave, since
decisions combine its frozen scores with the current block word. Queries
use their own current child groups. This supplies the maintenance
invariant needed to make the counting bound algorithmically useful.

\textbf{Complete propagation and accounting.} Section 7 separates
input-table repair from output propagation, including phases in which
the input changes but the output does not. The transaction order and the
work ledger in Section 8 account for edited candidate paths, threshold
rebuilding and interval repair. With the stated dependencies and
adversary model, the resulting balanced exponent is \(2/3\), compared
with \(3/4\) in
\href{https://hexagonmath.org/pdf/2612.07732v1\#page=2}{Andersson {[}1,
Theorem 1.2{]}}. Assignments are amortized, queries are worst-case, and
correctness is simultaneous over the prescribed operation horizon.

\subsection{Why the exponent improves, and what a further improvement requires}
The improvement is obtained by making the shared representation usable throughout an epoch. Lemma 1, through (3)--(4), identifies an exact signature for the rightmost winner. Lemma 2 makes these signatures composable using terminal scores. Lemma 3 bounds the number of occupied classes by $O((b+s^2)h)$ through the profile comparison (5). Lemma 4 and the construction in Section 5 discover the snapshot groups without enumerating their memberships. Finally, Lemmas 5--6 and the transaction invariant of Section 7 maintain the representation even when a frozen group loses every live member or an input changes without changing its output. These ingredients jointly justify the time and space accounting; a bound on the number of classes alone does not provide that accounting.

It is useful to examine the parameters before fixing them. Suppressing logarithmic factors, the sampling rule requires $s=\widetilde O(n/\tau)$ pivots, and there are $m=\lceil n/b\rceil$ blocks. The explicit work terms in Section 8.1 and the capped-index update charge give the parameterized upper-bound expression
\begin{equation*}
 \widetilde O\!\left(\tau+b+s^2+ms\right)
 =\widetilde O\!\left(\tau+b+\frac{n^2}{\tau^2}
                   +\frac{n^2}{b\tau}\right).
 \tag{6}\label{eq:balance}
\end{equation*}
This expression isolates the live-operation costs. Epoch rebuilding, the static split interface and peak space impose additional constraints described in Sections 5 and 8.2.

Writing $\tau=n^\alpha$ and $b=n^\beta$, the exponent supplied by this accounting is
\begin{equation*}
 E(\alpha,\beta)=
 \max\{\alpha,\beta,2-2\alpha,2-\alpha-\beta\},
 \qquad \min_{\alpha,\beta} E(\alpha,\beta)=\frac23 .
 \tag{7}\label{eq:exponent}
\end{equation*}
Indeed, $\max\{\alpha,2-2\alpha\}\ge 2/3$, and equality for all four terms is attained at $\alpha=\beta=2/3$. Thus changing the two parameters within this accounting cannot certify a better balanced exponent. Equation (7) is a limitation of the present upper-bound analysis, not a lower bound for dynamic range LIS.

Two distinct charges must be addressed to obtain a balanced exponent below $2/3$. First, retaining the present capped-index cost forces $\alpha<2/3$, which makes the quadratic pivot term $2-2\alpha>2/3$. A stronger class bound or a maintenance method that avoids paying for all classes would be needed. Second, even after eliminating that term, the constraints $\alpha<2/3$ and $\beta<2/3$ imply $2-\alpha-\beta>2/3$. The current traversal of pivot--block pairs therefore remains an independent obstacle. Progress would require a stronger propagation bound, aggregation across blocks, or a replacement for the present capped-index and sampling tradeoff. None of these improvements is established here.

Any proposed faster maintenance must also preserve exact winner recovery, handle changed inputs with unchanged outputs, and account for records allocated over the entire epoch. The simultaneous correctness argument additionally relies on the answer-only adversary and the active sampled witness. These requirements explain why a purely combinatorial compression improvement does not automatically improve the final theorem.

\subsection{Dependency graph for Theorem 1}
Figure 1 records the principal logical dependencies. An arrow means that the target uses the source. Nodes for sections denote the construction or invariant proved there, while numbered lemma nodes refer to the statements of this paper. External inputs are linked to their cited sources. Equations (6)--(7) explain the parameter bottleneck and are separate from the correctness proof.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
 box/.style={draw,rounded corners,align=center,text width=5.2cm,font=\small,inner sep=5pt},
 arr/.style={-{Latex[length=2mm]},thin},
 node distance=9mm and 9mm]
\node[box] (a) {\href{https://hexagonmath.org/pdf/2612.07732v1}{[1] Andersson}\\Capped index; static subarray index\\Window inequality (2)};
\node[box,right=of a] (b) {\href{https://hexagonmath.org/pdf/2612.06589v1}{[2] Akiba}\\Rectangle lengths and winning sites\\External Lemmas 3.1 and 5.1};
\node[box,below=of a] (c) {Transfer (1); candidate bound (3)\\Lemma 1: signature (4)\\Lemma 2: exact merge};
\node[box,below=of b] (d) {Lemma 4: arbitrary-position split\\Section 5.1: static schedule};
\node[box,below=of c] (e) {Lemma 3: class count\\Profile comparison (5)\\$O((b+s^2)h)$ classes};
\node[box,below=of d] (f) {Section 5.2: snapshot construction\\Run discovery and immutable lookup};
\node[box,below=of e] (g) {Lemmas 5--6: independent lookups\\and local interval repair\\Sections 6--7: live invariant};
\node[box,below=of f] (h) {Section 2: sampled active witnesses\\Section 8.3: ideal-run coupling\\Simultaneous exactness};
\node[box,below=of g] (i) {Sections 8.1--8.2: work and memory\\Epoch rebuild amortization\\Operation balance (6)};
\node[box,below=of h] (j) {Theorem 1\\Initialization and space $n^{1+o(1)}$\\Amortized updates and worst-case\\queries $\widetilde O(n^{2/3})$};
\draw[arr] (a)--(c);
\draw[arr] (b)--(d);
\draw[arr] (c)--(e);
\draw[arr] (d)--(f);
\draw[arr] (e)--(f);
\draw[arr] (c.west) to[bend right=25] (g.west);
\draw[arr] (f)--(g);
\draw[arr] (e)--(g);
\draw[arr] (g)--(i);
\draw[arr] (g)--(h);
\draw[arr] (f.east) to[bend left=18] (j.east);
\draw[arr] (i)--(j);
\draw[arr] (h)--(j);
\draw[arr] (a.west) to[bend right=40] (i.west);
\end{tikzpicture}
\caption{Principal dependency DAG. The edge from the external capped index to the cost ledger supplies its separate amortized charge. The correctness node uses the sampling and pivot reduction of Section 2, together with the exact live-query invariant of Sections 6--7.}
\end{figure}

\subsection{2. Model and pivot
reduction}\label{model-and-pivot-reduction}

Use \(\Theta(\log(n+2))\)-bit words with a sufficiently large constant
for polynomial-size keys, addresses and counters. Rank equal values by
decreasing position. In the forward orientation one can use
\(1+(A[i]-A_{\min})n+(n-i)\), where \(A_{\min}\) is the
\textbf{universe} minimum. Thus equal values cannot be used twice in a
strictly increasing chain. All occupied keys are distinct. They lie in a
fixed range \([1,U]\) with \(\log(U+1)=O(h)\). No live key changes rank
when another cell is assigned. The reverse orientation reverses position
order and sends key \(z\) to \(U+1-z\). Zero and \(U+1\) are sentinels.

Take \(b=\tau=\lceil n^{2/3}\rceil\). In each orientation partition the
positions into blocks of length \(b\), except possibly the last.
Maintain one independent capped index on the original array, with answer
\(\min(\tau,\operatorname{LIS}(A[l..r]))\). By
\href{https://hexagonmath.org/pdf/2612.07732v1\#page=1}{Andersson,
Theorem 1.1 {[}1{]}} it costs \(O(nh^4)\) to construct, \(O(nh^5)\)
space, \(O((\tau+1)h^5)\) per assignment amortized, and \(O(h^2)\) per
query. It can run continuously across epochs.

At the start of an epoch take a snapshot. Let
\(B=\lceil\log_2(2T/\delta)\rceil\) and choose the largest power of two
\(w\le\tau/(2B)\). Partition forward positions into consecutive strata
of length \(w\), padding the final one with empty dummy positions.
Independently sample one position uniformly from each stratum using
\(\log_2 w\) unbiased bits. Ignore empty samples. Use the same sample in
both orientations. For sufficiently large \(n\) we have \(w\ge 1\),
\(s=\lceil n/w\rceil=O(n^{1/3}h)\) as an upper bound on the number of
pivots, and at most \(2+\lceil b/w\rceil=O(h)\) pivots in any block of
either orientation.

Each pivot retains its position \(p\) and its snapshot floor \(a_p\)
throughout the epoch. Deactivate it on the first assignment to \(p\),
even a write of its old value. \textbf{Continue maintaining its profiles
at the original floor.} Only the final maximum excludes it. This avoids
deleting or renewing a pivot throughout the structure.

For an active \(p\in[l,r]\), let \(R_p(r)\) be the best length after
\(p\) through \(r\) with keys above \(a_p\). Define \(L_p(l)\) as the
symmetric continuation in the reversed orientation. Return the maximum
of the capped answer and all \(L_p(l)+1+R_p(r)\) over these pivots. Each
candidate is attainable by concatenation. An active pivot on an optimal
chain gives its full length. Section 8 proves that the sample suffices
simultaneously for the entire run.

\subsection{3. Block search and exact signature
merge}\label{block-search-and-exact-signature-merge}

\subsubsection{3.1 The transfer}\label{the-transfer}

Use one orientation. Write \(M_D(u,v)\) for the LIS length in a word
\(D\) restricted to keys in \((u,v]\). Empty cells are skipped. If the
boundary immediately before a block is \(e\), define the incoming row
for each \(p\le e\) by

\[
g_{p,e}(v)=M_{A[p+1..e]}(a_p,v),\qquad a_p\le v\le U.
\]

Write \(g_p\) when the boundary is understood. Use superscript \(0\) for
the same function in the epoch snapshot. Appending a word \(D\) gives
the transfer

\[
\mathcal T_D(g_p,v;I)=
 \max_{u\in I\cap[a_p,v]}\{g_p(u)+M_D(u,v)\}. \tag{1}
\]

All splits are integers. The default interval \(I\) is \([0,U]\), and
the empty maximum is \(-\infty\). With the default interval, (1) is the
output profile. Split an optimal chain at its last key before \(D\),
using \(a_p\) if that part is empty. Conversely, any permitted split
concatenates two feasible chains. Each boundary score belongs to a
\textbf{single} pair \((p,e)\), even when read as one block's output and
the next one's input.

Sorting the occupied entries of \(D\) by key and reading their positions
turns a value-window query into an ordinary subarray LIS query. By
\href{https://hexagonmath.org/pdf/2612.07732v1\#page=5}{Andersson,
Lemmas 2.2 and 2.4 {[}1{]}}, a word of at most \(b\) positions has an
\(O((b+1)h^2)\) static index with \(O(h^2)\) probes, and

\[
M_D(u,v)+M_D(u',v')\ge M_D(u,v')+M_D(u',v)
\quad (u\le u'\le v\le v'). \tag{2}
\]

Thus the advantage of a larger split over a smaller one is nondecreasing
in the cap. The least and the greatest maximizing splits of the
unrestricted transfer are both nondecreasing. Indeed, if an old
maximizer is larger than a new one, both are legal at both caps and (2)
forces both to maximize at both caps. This rules out a decrease of
either extremal maximizer.

\subsubsection{3.2 Candidates and threshold
decisions}\label{candidates-and-threshold-decisions}

For a block use the sorted candidate set
\(\{z-1:z\text{ is a key of the block}\}\). During a one-cell phase use
the set for the version \textbf{with} the key present. Every temporary
word is a subsequence of that version. A query prefix also uses its full
block's set.

For any nonempty clipped split interval \([A,B]\), test \(B\) directly
and all candidates in \([A,B]\). From a noncandidate integer \(u<B\)
moving to \(u+1\) leaves \(M_D\) unchanged and cannot decrease \(g_p\).
This proves sufficiency even if the interval contains no candidate.

Store candidates in a sparse, fixed-depth binary trie on \([0,U]\)
padded to a power of two. A node stores its number of occupied leaves,
minimum and maximum candidate and child pointers. Its nonempty candidate
list \(u_1<\dots<u_d\) is consecutive in sorted order. Empty children
need no records. Unary nodes forward to their only child. Sorted
intervals decompose into \(O(h)\) full nodes by two boundary descents. A
full-node search is allowed only if \(a_p\le u_1\) (eligibility) and
\(v\ge u_d\). No comparison uses a fictitious extension below a pivot's
floor.

For \(i<j\) one has

\[
0\le M_D(u_i,v)-M_D(u_j,v)\le j-i . \tag{3}
\]

Each removed key \(z\in(u_i,u_j]\) supplies a distinct candidate \(z-1\)
in \([u_i,u_j)\). The bound also holds for every filtered word.

\textbf{Lemma 1 (signature).} For an eligible row let \(f_i=g_p(u_i)\)
and put

\[
C_i=i+\max_{j\ge i}(f_j-j),\qquad
\sigma=(C_{i+1}-C_i)_{i=1}^{d-1}. \tag{4}
\]

The entries of \(\sigma\) are bits. For a fixed node, word and legal
cap, \(\sigma\) determines the rightmost maximizing candidate.

\emph{Proof.} We have \(C_d=f_d\) and \(C_i=\max(f_i,C_{i+1}-1)\), with
\(f_i\le f_{i+1}\le C_{i+1}\). If \(C_i>f_i\), some \(j>i\) gives
\(C_i=f_j-(j-i)\). By (3), its original score at \(j\) is at least the
inflated score at \(i\). Therefore inflation preserves the optimum and
cannot create a new rightmost winner. The signature determines \(C\) up
to a common additive constant, which cancels in every comparison.
\(\square\)

Group eligible pivots by signature at each branching node. For each
group and indexed word store only the least \(v\in[u_d,U]\) at which the
right child ties or beats the left, or \(U+1\) if none. By (2), this is
a suffix test. By Lemma 1, the decision is the same for every group
member. Build it by bisection, comparing the two child optima for one
representative with \textbf{already built} child tables. During lookup
choose the corresponding child and continue with the \textbf{querying
pivot's own} child signature. At the leaf use the true score
\(g_p(u_i)+M_D(u_i,v)\). The parent preserves the right child's bits,
but may hide part of the left child's local signature.

\subsubsection{3.3 Signature data
structure}\label{signature-data-structure}

\textbf{Lemma 2 (merge).} Given two nonempty children's local
signatures, their candidate counts, and each child's actual score \(f\)
at its last candidate, the parent signature is computable in \(O(h^2)\)
time and new words, in addition to retrieving those inputs.

\emph{Representation.} Use a persistent binary tree with the branching
shape of the candidate trie. A leaf represents one candidate and zero
differences. For an internal node, the string is the concatenation of
the left differences, a single bridge bit and the right differences.
Store the number of candidates and sum of bits. Intern each tuple of two
child IDs and the bridge bit in an exact balanced dictionary, with a
distinct singleton ID. Equality of IDs is equality of strings \textbf{at
the fixed shape}. Unary nodes are skipped. Also maintain for each shape
the all-ones version, made in one join from its child versions.
Candidate-path changes create only \(O(h)\) new shapes. IDs are never
reused during an epoch.

Prefix sums use lengths and sums along a single path in \(O(h)\). To
overwrite a suffix of bits by ones, skip disjoint subtrees, replace a
wholly covered subtree by its prebuilt all-ones version, and at a
partially covered join replace the bridge if necessary and descend into
at most one partially covered child. Path copying and reinterning take
\(O(h^2)\), as does changing one bit. The dictionary has polynomially
many entries by the space accounting in §8, or by the crude bound of
polynomially many operations each creating at most polynomially many
tuples.

\emph{Merge proof.} Let the left size be \(m\) and the local normalized
values be \(C^L,C^R\). Each child value is recovered by subtracting the
remaining bit sum from the child's actual terminal score. The right part
is unchanged, and on the left (4) gives

\[
C_i=\max\{C_i^L,\ C_1^R-(m+1-i)\}.
\]

The quantity \(C_i^L-i\) is nonincreasing. Bisect for the last \(j\) at
which the old value is at least the line, using \(j=0\) if none. If
\(j=m\) preserve the left string. If \(j=0\) use all ones. Otherwise
preserve bits before \(j\), set bit \(j\) to \(C_{j+1}-C_j^L\), and set
the remaining left bits to one. Finally join with bridge \(C_1^R-C_m\).
Both explicitly computed bits belong to \(\{0,1\}\) by Lemma 1.
Bisection needs \(O(h)\) prefix probes, and the two edits copy \(O(h)\)
nodes. The child records retain their independent local strings.
\(\square\)

\subsection{4. The counting lemma}\label{the-counting-lemma}

\textbf{Lemma 3 (current class count).} For any current array, any \(s\)
pivot positions with fixed floors, and any one block, the total number
of occupied signature classes over all its nodes is \(O((b+s^2)h)\).

\textbf{Proof.} First fix two pivots \(p<q\le e\), with floors \(a,c\).
Let \(F(t)\) be the first pivot's profile through and including position
\(q\), and let \(J(t,v)=M_{A[q+1..e]}(t,v)\). On the common domain
\(v\ge\max(a,c)\),

\[
g_p(v)-g_q(v)=\max_{a\le t\le v}\bigl(F(t)+J(t,v)-J(c,v)\bigr). \tag{5}
\]

For \(t\le c\) each term is nonincreasing in \(v\) by (2). For \(t>c\)
each term is nondecreasing once available and additional terms can
enter. Call these two sets low and high. Their maxima are respectively
nonincreasing and nondecreasing. This also proves the valley property of
\href{https://hexagonmath.org/pdf/2612.06589v1\#page=4}{Akiba, Lemma 2.1
{[}2{]}} in the form needed here.

A low optimum at one cap certifies a low optimum at every smaller common
cap, and a high optimum certifies a high optimum at every larger common
cap. Consequently the common eligible candidates can be cut into a low
prefix and high suffix. Either may be empty. If both are nonempty, leave
just the gap at that cut undecided. On the gaps to its left the
increments of \(g_p\) are at most those of \(g_q\). On its right the
increments of \(g_p\) are at least those of \(g_q\). If one side always
wins, the order is the same throughout.

For each pair with such a gap, mark both pivots at every node containing
both gap endpoints. There are \(O(h)\) such nodes per pair. Marks are
assigned even at ancestors where one pivot is ineligible. At a given
node omit ineligible pivots and set aside marked ones. For any two
remaining pivots the entire vectors of adjacent increments

\[
(f_{i+1}-f_i)_{1\le i<d}
\]

are ordered coordinatewise. Sorting by their sums \(f_d-f_1\) therefore
orders every coordinate simultaneously. Equal sums imply equal vectors.
In this order each signature bit is nondecreasing, since

\[
C_{i+1}-C_i=1
\quad\Longleftrightarrow\quad
\exists j>i\text{ with } f_j-f_i\ge j-i .
\]

Thus the unmarked rows have at most \(d\) runs of equal signatures.
Marked eligible rows add at most one class each. The sum of \(d\) over
all nodes is \(O(bh)\), since each leaf has \(O(h)\) ancestors. The sum
of all marks is \(O(s^2h)\). This proves the lemma. \(\square\)

\textbf{Why this improves the operation time.} The marks and orders are
needed to construct the initial groups efficiently. After an edit the
algorithm keeps actual group memberships. It never has to locate new
turning gaps in any block during an epoch. The lemma counts occupied
groups afresh for the current array whenever new thresholds must be
built. It applies also to temporary filtered words, whose signatures use
the same incoming profiles and candidate set.

\subsection{5. Constructing the snapshot without expanding the
groups}\label{constructing-the-snapshot-without-expanding-the-groups}

\subsubsection{5.1 A static split at an arbitrary
position}\label{a-static-split-at-an-arbitrary-position}

We require the following two queries on the original snapshot.

\begin{itemize}
\tightlist
\item
  Return the length for any rectangle of positions and keys in
  \(O(h^5)\).
\item
  For a positional cut \(q\) in such a rectangle, produce one maximizing
  key split \(t\) in \(O(h^7)\). On keys \((a,v]\), a split means using
  \((a,t]\) on positions through \(q\) and \((t,v]\) after \(q\).
\end{itemize}

\textbf{Choice of schedule.} Use
\href{https://hexagonmath.org/pdf/2612.06589v1\#page=11}{Akiba, §5.3
{[}2{]}} in both orientations. Keep \(u=e=1\) as in the Quick row of
Table 3, and increase its group parameter from \(L\) to \(L+1\).
Specifically, let \(H=h-2\), \(L=1+\lfloor\log_2(H+1)\rfloor\), and take
\(m=L+1\). This \(m\) is local to the static construction. It satisfies
\(1\le m\le H+1\) for \(H\ge 2\) and \(2^m\le 4(H+1)\). Thus
\href{https://hexagonmath.org/pdf/2612.06589v1\#page=12}{Equation (8)
and the word costs in §6.1 {[}2{]}} give \(O(h^4 2^m)=O(h^5)\) time per
length query. Construction time and peak words are bounded by

\[
O\!\left(nh^8\,2^{\lfloor H/m\rfloor+\lfloor m/2\rfloor}\right)
=O\!\left(nh^9\,2^{\lfloor H/m\rfloor}\right).
\]

To see why the full overhead fits the exponent in §1, set \(x=\log_2 n\)
and \(y=\log_2 x\). Then \(x\le H\le x+2\) and \(m\ge y+1\). For
sufficiently large \(n\),

\[
\frac{x}{y}-\frac{H}{m}
\ge \frac{x}{y(y+1)}-\frac{2}{y+1}
\ge 16\log_2 h.
\]

The last inequality holds because \(x=2^y\) and \(\log_2 h=y+o(1)\).
Exponentiating gives
\(h^{16}2^{\lfloor H/m\rfloor}\le 2^{x/y}=n^{1/\log_2\log_2 n}\). This
includes the entire logarithmic factor used for rebuilding in §8.2.
Increasing \(m\) by one only doubles the \(2^m\) factor in the static
query bound.

\textbf{Snapshot ranks.} To keep the index size at exactly \(n\)
positions, replace holes by distinct dummy keys below all real keys
\textbf{after} orienting the array. Rank these \(n\) keys as a
permutation. A floor \(a\ge0\) maps to the number of snapshot keys
(including dummies) at most \(a\), and similarly for the cap. Thus
dummies are excluded from every legal request. Map a returned split rank
equal to the lower rank back to the requested floor. For a larger
returned rank use the real key of that rank. The sets on both sides of
the split are unchanged by this translation. Empty position intervals
and empty bands need no oracle. The first operation follows directly,
with threshold translation by binary search.

\textbf{Lemma 4 (second operation).} The static index's internal solvers
suffice to return a split at \(q\). No chain is enumerated.

\emph{Proof.} First consider one of the dyadic index cuts \(X\) prepared
by \href{https://hexagonmath.org/pdf/2612.06589v1\#page=6}{Akiba, §3
{[}2{]}}, with the requested interval meeting both children. Below,
floors and caps are in snapshot ranks. There are \(O(h)\) left groups.
For each, retain its winning site, which the guide solver already
returns by
\href{https://hexagonmath.org/pdf/2612.06589v1\#page=10}{Lemma 5.1
{[}2{]}}. Include both endpoints \(a,v\) in the candidate list, and keep
the winning sites lying in \((a,v]\). For each retained split evaluate
the true left and right rectangle lengths using the \textbf{unmodified
length queries}, and take the best sum.

To see why this list suffices,
\href{https://hexagonmath.org/pdf/2612.06589v1\#page=7}{Akiba, Lemma 3.1
{[}2{]}} expresses the answer as the maximum of a right-only option and
decoded group scores. The right-only option is covered by \(a\). A site
at most \(a\) decodes to at most zero. A site above \(v\) decodes to at
most the left group's value at \(v\), covered by the all-left endpoint.
At a legal site the decoded score is bounded by the true split score
there, since dropping the first-letter restriction can only help. Hence
some retained true score is at least the answer, while concatenation
bounds every true score by the answer. This costs \(O(h^6)\) per cut.
Internal queries here are length calls, with no recursion for split
recovery.

Now use the lowest dyadic node containing both ends of the current
interval \([i,j]\), so \(i\le X<j\). Its solver exists because the cited
construction preprocesses every node. If \(q=X\) return the selected
split \(z\). If \(q>X\) recurse in \([X+1,j]\) with band \((z,v]\). The
returned split \(t\ge z\) is also optimal at \(q\) in the original
interval. Concatenate an optimal left chain in \((a,z]\) to the first
part of the recursive optimum. The result attains the original optimum
at \(t\). The case \(q<X\) uses the left problem with band \((a,z]\) and
appends the omitted right chain. A cut before the interval returns
\(a\), a cut at or beyond its end returns \(v\), and a band of zero
width returns its sole split. The index-tree depth falls by at least one
at every recursion. This proves the stated cost. \(\square\)

Keep a sorted array of initial candidates per block so bisection steps
use rank access and the first common candidate is found by a lower-bound
query. For a pair \(p<q\le e\) the needed split is at \(q\) on positions
\([p+1,e]\) and keys \((a,v]\). At each common candidate cap used in a
bisection, classify the returned split as low if \(t\le c\) and high
otherwise, as in (5). Begin with virtual low and high endpoints just
outside the common list. At the midpoint move the corresponding endpoint
inward. Low certifies the entire preceding prefix and high the entire
following suffix by Lemma 3. Thus inconsistent tie choices are harmless.
If both final adjacent endpoints are real, mark the two pivots at the
lowest common ancestor of the leaves and all its ancestors. With a
virtual endpoint no gap needs marking. Empty common lists need no
probes.

\subsubsection{5.2 Building only the required
records}\label{building-only-the-required-records}

Let the snapshot trie be fixed. Deduplicate marks by node and pivot,
including at nodes where the pivot is ineligible. Call the eligible
unmarked pivots of a node \textbf{ordinary}. Each ordinary pivot of a
parent is ordinary at both children. Eligibility persists under
restriction, and a mark at a child would mark the parent. Restricting
componentwise ordered increment vectors preserves the order.

\textbf{Top-down pass.} Represent each ordinary list by a persistent
order-statistic AVL sequence. A rank selection takes \(O(h)\) time. An
insertion at a specified rank copies a search path and its balancing
nodes in \(O(h)\) time and words. Reuse the parent's sequence root and
insert only additions by bisection on the node's total rise
\(g^0_p(u_d)-g^0_p(u_1)\). Inherited pivots retain their relative order,
even on new ties.

To find the additions, decompose each pivot's eligible suffix into
maximal trie nodes and attach its ID to those nodes. At a node inspect
these entries and its parent's marks, deduplicate, and check eligibility
and marks at the node and its parent. Retain exactly the ordinary pivots
missing from the parent. Each test needs a floor comparison and a
mark-dictionary lookup, with no search through the parent's list. At the
root only the attached entries are needed. A newly ordinary pivot either
just became eligible or was marked at the parent. Each parent mark is
inspected at most twice. This uses \(O((s+s^2)h)\) entries per block,
including the cost of discovering which rows to insert. A row does not
have to be copied to every descendant.

\textbf{Bottom-up pass.} At each node obtain any eligible row's
signature from the two already constructed child lookups and the two
\textbf{snapshot} terminal scores by Lemma 2. A leaf gives the empty
string. Compute the signatures of marked eligible pivots individually.
In the ordinary list find the end of each maximal constant run by
bisection on equality to the run's first signature, with rank selection
and signature probes. By Lemma 3 no signature returns after it changes.
Do not visit all members of a run.

For each ordinary run store its maximum total rise and its signature.
Equal rises imply identical increments, hence identical signatures, so
consecutive run maxima are strictly increasing. Store marked eligible
IDs separately with their signatures. Keep one representative ID for
each distinct signature across both sources by taking a run's first ID
or a marked ID. The lists used for rank selection can now be discarded.
Retain no inverse-rank maps.

\textbf{Frozen lookup} \(\operatorname{Base}(N,p)\) for a snapshot node
\(N\) and eligible pivot \(p\) first checks the marked dictionary.
Otherwise compute the total rise using the snapshot rectangle index and
return the first run whose maximum rise is at least this number. This
uses only the two endpoint scores and a binary search, even if all
ordinary rows tie. The operation is local to \(N\) and never recursively
searches for a signature. This also explains why a signature probe
during the bottom-up construction is inexpensive.

There are \(O((b+s^2)h)\) trie nodes, marks, runs and representatives in
total per block. Each run incurs \(O(h)\) probes. The pair searches,
persistent insertions, and group formation are charged separately in §8.
This is a construction algorithm, beyond the size bound of Lemma 3.

\subsection{6. Maintaining the groups over an arbitrary
epoch}\label{maintaining-the-groups-over-an-arbitrary-epoch}

\subsubsection{6.1 Stored state}\label{stored-state}

For every \((p,e)\) store a sparse ordered map of signed endpoint
corrections with subtree sums. Its prefix sum at \(u\) plus
\(g^0_{p,e}(u)\) gives \(g_{p,e}(u)\). The maps start empty. Add
\(\eta\) on \([\alpha,\beta)\) by adding \(\eta\) at \(\alpha\) and
\(-\eta\) at \(\beta\). A finite sentinel \(U+1\) is permitted. An empty
interval is ignored. Preallocating the map roots costs only
\(O(s\lceil n/b\rceil)\).

At every nonempty candidate node maintain the following records. For
clarity the same conventions can be used at unary nodes and leaves,
which need no decision threshold.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Record
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Contents and lifetime
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Frozen directory & Snapshot lookup tables of §5.2 and one permanent
representative per original signature. Present only while this subtree's
candidate set is untouched. \\
Override map & Pivot ID to \textbf{current} signature for individual
overrides. If the frozen directory is absent, all eligible rows are
explicit. \\
Explicit groups & Only nonempty buckets of overridden IDs, keyed by
their \textbf{current} signature. Each bucket is a balanced set with a
pointer to one member. \\
Decision tables & One cap per frozen group and one per explicit group
for the word being searched. A temporary word gets separate tables. \\
\end{longtable}

A row's current lookup uses its override if present and otherwise its
frozen lookup. A row in the override map may still have a frozen record.
A signature may occur in both directories, in which case two thresholds
suffice. In particular \textbf{no operation removes an ID from a frozen
run}. At initialization all directories are frozen and all override maps
are empty. Build the first full-word thresholds by the following
bottom-up procedure.

If a candidate is inserted or removed, discard the directory roots of
every node on that fixed trie path, prune empty nodes, and give each
surviving or new path node a new all-explicit directory. Fill these
directories bottom-up for at most \(s\) pivots per node using current
child lookups and current terminal scores. No off-path directory is
touched. Do this even when the candidate set happens to return to its
original state. A node with a frozen directory therefore has a frozen
directory at every descendant. A node without one may have either kind
of child.

\subsubsection{6.2 Recomputing thresholds when the word
changes}\label{recomputing-thresholds-when-the-word-changes}

\textbf{Lemma 5 (two independent lookups).} Let \(D\) be any permitted
word for the current candidate set. Its thresholds can be built by a
bottom-up traversal of the current trie, with one bisection per group
header. No scan of the members of a group is required.

\emph{Proof.} Distinguish two modes.

\begin{itemize}
\tightlist
\item
  \textbf{Frozen mode.} For a frozen header use its permanent
  representative, the snapshot child lookups, and the snapshot incoming
  score \(g^0_p\) at leaves. The block contribution is always \(M_D\),
  including when \(D\) differs from the snapshot block. All descendant
  candidate lists are unchanged. Inequality (3) holds because the
  \textbf{current} candidate superset covers \(D\). In particular the
  old row need not be the current row of any pivot.
\item
  \textbf{Current mode.} For an explicit header choose one currently
  overridden member of that bucket. Descend with that pivot's current
  child lookups and use its current \(g_p\) at leaves. A current lookup
  that has no override at a node reads the frozen threshold for its base
  signature, then continues in \textbf{current mode}, with the same
  pivot. Its children can have overrides.
\end{itemize}

Induct on height, with true leaf scores as base. In frozen mode the
child answers give the correct frozen representative's decision by (2),
which transfers to every row with the same signature by Lemma 1. In
current mode the child answers are correct by induction. The same
argument gives the explicit decision. In the fallback case, equality of
the current local signature with the frozen one suffices to transfer the
winning \textbf{side}. It does not assert equality of child signatures
or absolute scores. The final score is read in the requested mode. Thus
even a frozen header whose entire original membership has moved still
serves as a valid certificate for its signature. \(\square\)

Here is pseudocode for a full-node call. Each comparison uses the table
built for the specified word.

\begin{verbatim}
Full(N, p, v, mode, D)
    while N is internal
        if N has just one child
            N = that child
            continue
        if mode == current and p belongs to N.overrides
            k = N.overrides[p]
            c = D.explicit_cut[N,k]
        else
            k = Base(N,p)
            c = D.frozen_cut[N,k]
        N = N.right if v >= c else N.left
    return score(mode,p,N.key) + M_D(N.key,v)
\end{verbatim}

To build a threshold, compare the two children using Full for the chosen
representative in the stated mode. Do not query the parent being built.
A temporary prefix, a filtered word and the actual block each have their
own \(M_D\) and decision tables. Only membership data are shared.

\textbf{Header accounting.} Frozen headers on surviving nodes are a
subset of the originally constructed headers, hence \(O((b+s^2)h)\).
Every explicit header has a current witness, so at a completed state
their count is at most the current class count in Lemma 3. This yields
the same asymptotic bound for their sum. A balanced map of nonempty
buckets can be traversed in time linear in its number of headers. No
historical signatures, empty buckets or member lists are enumerated.
During a partially committed phase we do not run a whole-trie rebuild on
a downstream block. Even then the explicit header count is bounded by
the union of the before and after class sets plus the paths in progress.
Allocated memory is accounted for separately from live headers.

\subsubsection{6.3 Interval repair for a fixed block
word}\label{interval-repair-for-a-fixed-block-word}

\textbf{Lemma 6 (locality).} Suppose one valid input profile becomes
another by adding a constant \(\eta\) on \([\alpha,\beta)\) and changing
nothing elsewhere. Only nodes on two boundary paths can need
classification or threshold writes. Each such node requires
polylogarithmic work, which may include reads outside the paths.

\emph{Proof.} A node whose candidate span is inside the interval has all
its raw scores shifted equally. Every \(C_i\) shifts by the same amount,
so no signature bit changes. A disjoint span changes nothing. The only
remaining nodes contain a candidate on each side of at least one cut,
before \(\alpha\) or before \(\beta\). At each depth ordered candidate
spans are disjoint, giving at most two such nodes. Descend from the root
using stored minima and maxima to skip wholly covered or disjoint spans.
Even when a cut is in a gap, this visits only the two boundary paths and
their immediate children. No absolute leaf scores have to be rewritten.

Apply the two endpoint corrections first. On return from the recursive
calls obtain the new local signature of the affected pivot from the now
correct child signatures and the \textbf{current} terminal scores. Skip
an ineligible node itself, while still visiting relevant descendants.
Before changing the local record, the old ID is still supplied by its
override or by Base, which uses only snapshot scores. If the ID agrees,
no action is needed. If it changes, perform the following steps.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If the old ID was explicit, remove the pivot from that bucket. If
  empty, delete the header and its threshold. Otherwise a member is
  available by the minimum of the balanced set. Never edit a frozen
  record.
\item
  Set the override to the new ID and insert the pivot into its explicit
  bucket, even if that ID also exists in the frozen directory. The
  override can stay explicit until the path or epoch is reset.
\item
  For a new explicit bucket compute its threshold using this pivot in
  current mode. For an existing bucket keep its threshold. This is valid
  because the word and node are fixed and the ID determines the winning
  side.
\end{enumerate}

The induction is valid even if the unchanged parent ID masks changed
children. The parent stores only a decision, and child lookup on a later
search uses the query pivot. No other pivot's signature has changed. In
particular a change of representative in a surviving bucket needs no
propagation. \(\square\)

Thus one repair needs \(O(h)\) local changes. A node touched on many
successive assignments may eventually have many overrides. They are
charged once per actual operation that creates them. The algorithm never
scans that set to answer a query, repair a row or select a
representative. If the block word changes, updating the corresponding
candidate path can enumerate the \(s\) pivots on each of \(O(h)\) nodes.
This separate cost is charged in §8.

\subsection{7. Computing the intervals and scheduling
operations}\label{computing-the-intervals-and-scheduling-operations}

\subsubsection{7.1 Edited block}\label{edited-block}

Split an assignment into at most two phases, deleting the old key and
inserting the new key. In one orientation, let the affected block be
\(P\,y\,S\) in the present version and \(PS\) in the absent version.
Keep the real positions, including holes. For an earlier pivot the
incoming row is identical in the two versions. For \(a=a_p<y\), let
\(F(t)\) denote that row extended through \(P\), and set \(J=M_S\). For
\(v\ge y\) define

\[
\begin{aligned}
E(v)&=F(y-1)+1+J(y,v),\\
B_-(v)&=\max_{a\le t<y}\bigl(F(t)+J(t,v)\bigr),\\
B_+(v)&=\max_{y\le t\le v}\bigl(F(t)+J(t,v)\bigr).
\end{aligned}
\]

The best chain using \(y\) scores \(E\). The absent optimum is
\(\max(B_-,B_+)\) by splitting immediately before \(S\). The present
optimum exceeds the absent optimum by at most one, since deleting a
single key from a chain loses at most one. The difference is one exactly
when \(E>B_-\) and \(E>B_+\). By (2), \(B_- - E\) is nonincreasing and
\(B_+ - E\) is nondecreasing, including newly feasible high splits.
Bisect for the first cap satisfying the first strict test and the first
cap failing the second. Use \(U+1\) for a missing endpoint, and the
empty interval if the first endpoint is at least the second. There is no
change below \(y\) or when \(a\ge y\).

All earlier pivots share three transfer tables and an index for \(S\).
The subscripts on \(P\) and \(S\) below select keys while preserving
position order.

\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Quantity & Word \(D\) in (1) & Cap & Additional restriction \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(F(y-1)\) & \(P\) & \(y-1\) & none \\
\(B_-(v)\) & \(P_{<y}S\) & \(v\) & \(u\le y-1\) \\
\(B_+(v)\) & \(PS_{>y}\) & \(v\) & none \\
\end{longtable}

Here \(u\) splits at the \textbf{entrance} of the block, whereas \(t\)
splits just before \(S\). The second row permits exactly the chains
whose entire pre-\(S\) part lies below \(y\), including any part before
the block. Such a chain admits \(t\) equal to the last pre-\(S\) key, or
\(a\) if empty. The third row permits exactly the chains whose selected
part in \(S\) lies above \(y\). Take \(t\) to be the larger of \(y\) and
the last pre-\(S\) key, using \(y\) when empty. This proves both
restricted identities, including chains with an empty suffix. All three
words use the full present candidate list. In particular, no separate
tree of scores at the interior cut is constructed for each pivot.

A pivot in the edited block is handled directly. Ignore edits at or
before the pivot in this orientation. Otherwise scan the portion
strictly after the pivot twice, with and without \(y\), ignoring keys
below or equal to its fixed floor. Standard patience sorting gives the
minimum final key for each attainable length, so the profile at cap
\(v\) is the count of these tails at most \(v\). Merging the two sorted
lists recovers the interval of difference, with no scan of the universe.
It is an interval by the same argument with a local prefix and no
incoming word. This costs \(O(bh)\) per local pivot. There are \(O(h)\)
of them.

\subsubsection{7.2 Later blocks}\label{later-blocks}

For an unchanged block suppose its incoming present and absent profiles
differ by \(+1\) on \(I=[\alpha,\beta)\) and agree elsewhere. If \(I\)
is empty, that pivot's later differences are empty too. Otherwise let
\(V(v)\) be the \textbf{present} output.

\begin{itemize}
\tightlist
\item
  On deletion, \(V(v)\) is already stored at the next boundary.
\item
  On insertion it equals the larger of the stored old output and
  \(1+\mathcal T_D(g_{\mathrm{old}},v;I)\).
\end{itemize}

A present optimum survives unchanged in the absent version exactly when
some maximizing split lies outside \(I\). If every maximizing split is
inside, integrality and the loss of one at each such split give a
difference of exactly one. Hence test

\[
\mathcal T_D(g_{\mathrm{old}},v;[0,\alpha-1])<V(v),\qquad
\mathcal T_D(g_{\mathrm{old}},v;[\beta,U])<V(v).
\]

These outside scores are identical in both versions. The first test says
that the least present maximizer is at least \(\alpha\), and the second
says that the greatest is below \(\beta\). By (2) one is a suffix and
the other a prefix. Two bisections on \([a_p,U]\) recover the next
difference interval, including the case where the intersection is empty.
This step uses old decision tables only. No newly constructed downstream
block word is needed.

\subsubsection{7.3 Transaction order and
invariant}\label{transaction-order-and-invariant}

At an operation boundary every score map is exact, every eligible pivot
resolves to its true local signature, and all permanent thresholds are
valid for their current word. For each single-key phase do the following
independently in the two orientations, with both reading the same old
and proposed new key.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Prepare the affected block.} On insertion add \(y-1\) to its
  candidate trie and materialize the affected path as in §6.1. On
  deletion keep it until the calculations finish. In either case the
  incoming profiles for this block have not changed. The old full-block
  thresholds of this block are not needed. Build the temporary words in
  §7.1 from the present candidate list.
\item
  \textbf{Read old scores.} Find each pivot's outgoing interval from the
  affected block. Move forward through the other blocks using §7.2,
  storing each difference once at its boundary. Keep all score maps and
  later-block tables unchanged throughout this read pass. Pivots
  starting after the edited block have no differences. An empty
  difference ends the forward search for that pivot.
\item
  \textbf{Commit the edited word.} On deletion remove the candidate now
  and materialize the affected path for the final set. Build that
  block's new static word index and all its permanent thresholds by
  Lemma 5. The inputs to this block are unchanged. Regenerating just the
  path's thresholds would be insufficient because the word has changed.
\item
  \textbf{Commit boundary differences.} For each nonempty saved interval
  change its score map exactly once, with sign \(+1\) for insertion and
  \(-1\) for deletion. If there is a following block, immediately apply
  Lemma 6 to that row of the following block. In particular, repair a
  block with a changed input and an unchanged output. No later block
  reads another's partially updated state during the read pass. During
  commit only that row's own corrected child decisions are needed.
\end{enumerate}

Induction in the read pass gives the mathematical deltas. Lemmas 5 and 6
then restore the operation-boundary invariant. This also covers a block
becoming empty, with no trie and just the separate split-interval
endpoint. Finish the first phase before the next. Mark the sampled
position inactive on every assignment, including a no-op. The
independent capped index receives the assignment once.

\textbf{Query.} In each orientation locate the block containing the
terminal position. For all earlier pivots use a single temporary table
on its prefix through that position and evaluate (1) at \(v=U\). For
pivots in that block through the terminal position scan their local
continuation directly. Use the reversed terminal corresponding to \(l\)
and the forward one at \(r\). Combine only active pivots in the
requested interval as in §2. All temporary query data are discarded.

\subsection{8. Costs, arbitrary assignments and adaptive
correctness}\label{costs-arbitrary-assignments-and-adaptive-correctness}

\subsubsection{8.1 Work ledger}\label{work-ledger}

Let \(m=\lceil n/b\rceil\). Use balanced dictionaries keyed by
constant-size tuples. Ordered maps, rank selections, and dictionary
operations take \(O(h)\) worst-case time. Live state can be allocated in
a fresh arena per epoch. Drop obsolete roots without a traversal. Count
every allocated word, including discarded paths, against work performed.
Temporary query data use separate, resettable storage.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3000}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.4000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Unit of work
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Bound
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Accounting
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
One snapshot or live score & \(O(h^5)\) & Static index and one endpoint
prefix sum \\
One base or live ID & \(O(h^5)\) & At most two snapshot scores and run
or dictionary search \\
One merge including lookup & \(O(h^5)\) & Two child IDs and terminal
scores, then Lemma 2 \\
One full-node optimum & \(O(h^6)\) & At most \(O(h)\) ID lookups and one
leaf score \\
One interval optimum & \(O(h^7)\) & \(O(h)\) full nodes and one
endpoint \\
One threshold & \(O(h^7)\) & \(O(h)\) pairs of full-child lookups \\
One row in an unchanged block & \(O(h^8)\) & Two searches on caps and
\(O(h)\) path repairs \\
One replacement candidate path & \(O(sh^6)\) & At most \(O(h)\) nodes
materialized for at most \(s\) pivots \\
One word's tables & \(O((b+s^2)h^8)\) & Static index plus the two sets
of headers in Lemma 5 \\
Initial groups and tables per block & \(O((b+s^2)h^9)\) & Pair
certificates, orders, run discovery and initial thresholds \\
\end{longtable}

For the last line, each pair uses \(O(h)\) calls of cost \(O(h^7)\) and
at most \(O(h)\) marks. Each persistent insertion needs \(O(h)\) probes
of total rise and \(O(h)\) copied nodes. Each run takes \(O(h)\) probes
with rank selection and merge. Marks, eligibility entries, insertions,
runs and trie nodes together number \(O((b+s^2)h)\). Iteration over
these objects costs no more than the displayed bound. In particular, an
oracle call for each of \(bs\) initial memberships has not been charged
as a single operation.

Because \(s=O(n^{1/3}h)\), \(s^2=O(bh^2)\), \(mb=O(n)\) and
\(ms=O(n^{2/3}h)\), the cost beyond the static index at initialization
is \(O(nh^{11})\). One assignment uses at most four oriented phases.
Outside the capped index and epoch rebuilding its cost is bounded by

\[
O\big((b+s^2)h^8 + sh^6 + msh^8 + bh^2\big)
=O(n^{2/3}h^{10}).
\]

This includes storing the delta log and looping over pivot-block pairs,
even when none change. A query uses two temporary words, \(O(s)\)
interval queries and \(O(h)\) scans per orientation. It also fits
\(O(n^{2/3}h^{10})\) worst case. The theorem uses the larger power 16
throughout.

\subsubsection{8.2 Amortization and
memory}\label{amortization-and-memory}

Using \(H\) and \(L\) from §5.1, take
\(R=\lceil n^{1/3}\rceil\cdot 2^{\lfloor H/(L+1)\rfloor}\) assignments
per epoch. Thus \(R=n^{1/3+o(1)}\) and \(R\le\tau/2\) for all
sufficiently large \(n\). If this condition or the sampling condition in
§2 fails, use direct scans. For the stated polynomial parameter regime
this covers only a bounded initial range. Rounding can be done by
integer comparisons. For sampling, an integer upper bound \(B=O(h)\) on
\(\log_2(2T/\delta)\) suffices.

A complete rebuild and the retirement of the old arena cost
\(O(Rn^{2/3}h^{16})\) by the static construction in §5.1 and the ledger
in §8.1. This covers both the initial allocation and the words written
in \(R\) updates. By §5.1 this is \(O(n^{1+1/\log_2\log_2 n})\) time and
peak words. At most two such arenas coexist. Within an epoch, even an
adversary repeatedly changing the same boundary paths cannot produce
more allocated records than this work bound. The capped structure has
its own \(O(nh^5)\) space guarantee. Queries retain no changes,
including temporary interned objects. The bound on live memory therefore
does not grow with the number of queries. All time, address and
score-map counters require only \(O(h)\) bits.

In a prefix of \(u\) assignments there are at most
\(\lfloor u/R\rfloor\) rebuilds after initial preprocessing. Their total
charge is \(O(un^{2/3}h^{16})\). Include the capped structure's
amortized updates separately. For every sample and every run of \(u\)
assignments and \(q\) queries the total is

\[
O\!\left(n^{1+1/\log_2\log_2 n}+(u+q)n^{2/3}h^{16}\right).
\]

A single assignment that triggers a rebuild can cost more. No
amortization against future queries or against the probability of
editing a pivot is used.

\subsubsection{8.3 Probability under answer-only
adaptivity}\label{probability-under-answer-only-adaptivity}

Fix the adversary's private coins. Run it against an ideal exact-answer
oracle. This fixes the operation sequence, assignments since each epoch
boundary, and the query intervals independently of the samples. For
every ideal query with answer greater than \(\tau\), fix a canonical
optimum, for example the lexicographically first index sequence. At
least \(\tau+1-R\ge\tau/2\) of its positions have never been assigned in
the epoch. Each was occupied at the snapshot and would still be active
if sampled.

If stratum \(j\) contains \(k_j\) of those positions, independent
sampling within the epoch gives a miss probability at most

\[
\prod_j(1-k_j/w)
\le \exp(-\sum_j k_j/w)
\le \exp(-\tau/(2w))
\le \delta/(2T).
\]

Union bound over the at most \(T\) ideal queries, with no independence
assumption between queries. Until a first wrong answer, the real
operation sequence and edited positions agree with the ideal run. A
short answer cannot be wrong, and a long answer with an active sampled
witness cannot be wrong. A first error must therefore be one of the
ideal misses. Averaging over the adversary's coins finishes the
probability claim. This concludes the proof under the stated external
inputs. \(\square\)

\subsection{9. Dependency isolation and
checks}\label{dependency-isolation-and-checks}

\subsubsection{9.1 Fallback without the static rectangle
index}\label{fallback-without-the-static-rectangle-index}

The operation bound can be isolated from the static split interface. For
each pivot run patience sorting on its suffix above its floor, storing a
path-copied ordered tree of minimum tails at each block boundary. Rank
in that tree returns the snapshot score. One new key changes at most one
tail, so the sweep costs \(O(nh)\) per pivot. Initialize \textbf{every}
node explicitly for each eligible pivot. No frozen lookup, order or
split oracle is needed. Lemma 3 still applies as a counting proof to the
live groups. Sections 6--7 then work with explicit groups alone.

This version spends \(O(ns h^8)\) on a rebuild. Taking
\(R=\lfloor\tau/2\rfloor\) for large \(n\) preserves
\(\widetilde O(n^{2/3})\) amortized assignments and worst-case queries,
with \(\widetilde O(n^{4/3})\) preprocessing and peak space. The
stronger preprocessing and space claim in §1 uses §5.

\subsubsection{9.2 Attempts to falsify the
argument}\label{attempts-to-falsify-the-argument}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Shortcut or stress case
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Failure and repair
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Merge child IDs without scores & Singleton IDs are always empty.
\((0,0)\) and \((0,1)\) have different parent bits. Supply both true
terminal scores. \\
Use the parent's representative for a partial query & \((0,0,2)\) and
\((0,1,2)\) both normalize to \((0,1,2)\) but their first two entries
give different local signatures. Retain independent child records. \\
Keep the leftmost winner after compression & With \(f=(0,2)\) and block
contributions \((1,0)\), normalization gives \((1,2)\) and creates a
tie. Use the rightmost winner. \\
Omit an intervening candidate & A single gap can then remove two
increasing keys, violating (3). Keep a superset for temporary words. \\
Locate the turning point by neighboring score differences & A sequence
\((2,2,1,2,2)\) hides its dip behind flat portions. Use an optimal split
and the two monotonicity certificates. \\
Substitute a live row for an expired frozen representative & Its
signature may have changed. Rebuild the frozen decision with the frozen
score function and the current \(M_D\). \\
Stop all maintenance on first unchanged output & With floor 1, input
words \((5)\) and \((5,3)\) have different signatures on candidates
\((1,3)\). Appending block \((2,4)\) gives identical tails \((2,4)\).
Repair the input table even here. \\
Pay only for current group count & A single group may hold \(s\) members
at each of \(b\) nodes. Use run discovery, immutable lookup and sparse
overrides. Traverse headers only. \\
Let queries reveal the sample & A sample-aware adversary can assign each
pivot its old value, deactivating all of them, then query a long
increasing array. The guarantee excludes sample and timing leakage. \\
\end{longtable}

\subsubsection{9.3 Scope of the
guarantees}\label{scope-of-the-guarantees}

\textbf{Scope of the repair.} The proofs of Lemmas 1--6 and the
per-phase invariant address the gap between counting, construction and
maintenance. The proof relies on the cited precursor results under their
stated interfaces. The full rectangle and capped structures have not
been independently reimplemented here. The time proof is amortized for
assignments and depends on the answer-only adversary for correctness. No
claim is made for exposed randomness, arbitrary-precision keys, or a
strictly polylogarithmic excess over linear initialization.

\end{document}